\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[backend=biber,style=numeric,sorting=nyt,maxbibnames=99]{biblatex}
\hypersetup{pdftitle={A Marcinkiewicz theorem for polynomial signature cumulants},
 pdfsubject={A proof by finite tensor powers}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\sym}{sym}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\PBW}{PBW}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\ii}{\mathrm i}
\newcommand{\D}{\mathcal D}
\newcommand{\F}{\mathcal F}
\newcommand{\shuffle}{\mathbin{\amalg}}
\newcommand{\Id}{\mathrm{Id}}
\title{A Marcinkiewicz theorem for polynomial signature cumulants}
\author{Ilya Chevyrev\textsuperscript{1}, Peter K. Friz\textsuperscript{2,3}, Matteo Ravot Licheri\textsuperscript{2}\\[0.6em]\small\textsuperscript{1}Scuola Internazionale Superiore di Studi Avanzati (SISSA), Trieste \\\small\textsuperscript{2}Technische Universität Berlin\\\small\textsuperscript{3}Weierstrass Institute for Applied Analysis and Stochastics, Berlin}
\date{\today}

\begin{document}
\maketitle
\begin{abstract}
Let $X$ be a random grouplike tensor series over a finite-dimensional
real vector space, with integrable word coefficients. We prove that if
its signature cumulant $\kappa_X=\log_\otimes\E X$ is a tensor
polynomial, then
\[
             \kappa_X=H_0+\tfrac12\sum_{j=1}^r H_j^2
\]
for Lie polynomials \(H_0,\ldots,H_r\). In particular, its
Poincar\'e--Birkhoff--Witt degree is at most two. This proves the
Marcinkiewicz conjecture for expected signatures stated in a recent work of the authors. The proof compares the first and
second moments of matrix developments of \(X\). Passing to tensor
powers allows us to separate the number of Lie factors from their
tensor degrees.
As a consequence, \(X\) has the time-one law of a Stratonovich
equation driven by Brownian motion.
\end{abstract}

\section{Expected signatures and the main theorem}\label{sec:main}

The classical theorem of Marcinkiewicz~\cite{Marcinkiewicz_1939} says
that a real random variable whose characteristic function is the
exponential of a polynomial is Gaussian, possibly degenerate.
For a random path, the expected signature plays the role of the
moment generating function. What does polynomiality of its logarithm
tell us about the law of the signature? We show that the logarithm
is at most quadratic in Lie polynomials. Its tensor degree can be
arbitrarily large.

\paragraph{Tensor series.}
Let \(V\) be a finite-dimensional real vector space. Write
\[
  T(V)=\bigoplus_{j\ge0}V^{\otimes j},\qquad
  T((V))=\prod_{j\ge0}V^{\otimes j},\qquad V^{\otimes0}=\R .
\]
We use the concatenation product and write \(\pi_j\) for projection
onto tensor level \(j\). Elements of \(T(V)\) are called tensor
polynomials. The tensor degree of a nonzero polynomial \(x\) is the
largest \(j\) for which \(\pi_j x\ne0\). We call \(x\) homogeneous of
tensor degree \(j\) if \(x=\pi_j x\).
Fix a basis \(e_1,\ldots,e_a\) of \(V\). For a word \(w=i_1\cdots i_j\)
over \(\{1,\ldots,a\}\), let \(x_w\) be the
coefficient of \(e_{i_1}\otimes\cdots\otimes e_{i_j}\) in \(\pi_j x\).
Write \(x_\varnothing=x_0=\pi_0x\) for the scalar term.
We equip \(T((V))\) with the product Borel \(\sigma\)-field.
Measurability and integrability of all word coefficients are independent
of the basis since each level is finite-dimensional.

The coproduct \(\Delta\colon T(V)\to T(V)\otimes T(V)\) is the
unital algebra homomorphism determined by
\(\Delta v=v\otimes1+1\otimes v\) for \(v\in V\). We multiply by
concatenation in each factor. The coproduct extends to series with
values in
\(\prod_{p,q\ge0}(V^{\otimes p}\otimes V^{\otimes q})\), bidegree
by bidegree. A series \(x\) is \emph{grouplike} if \(x_0=1\) and
\(\Delta x=x\otimes x\). We call \(H\) \emph{primitive} if
\(\Delta H=H\otimes1+1\otimes H\).
Write \(L=L(V)\) for the Lie subalgebra of \(T(V)\) generated by \(V\)
under \([U,W]=UW-WU\). Its elements, the Lie polynomials, are primitive
since the primitive elements are closed under linear combinations
and brackets.

\paragraph{Signature cumulants.}
Our motivating example is the signature \(X=S_{0,T}(\mathbf Z)\)
of a random weakly geometric rough path \(\mathbf Z\) over an interval
\([0,T]\). For instance, if \(\mathbf Z\) is the Stratonovich lift
of a continuous \(V\)-valued semimartingale \(Z\), then
\[
 \pi_j X=\int_{0<t_1<\cdots<t_j<T}
         \circ dZ_{t_1}\otimes\cdots\otimes\circ dZ_{t_j},
 \qquad j\ge1,\qquad \pi_0X=1 .
\]
The shuffle identities for iterated integrals express precisely the
grouplike property, as recalled in Section~\ref{sec:eval}.
We work with arbitrary random grouplike series, without assuming
a path realisation.

Let \(X\) be such a series with integrable word coefficients.
Following the terminology of Bonnier and Oberhauser~\cite[Definition~3.3]{BO20}
and Friz, Hager and Tapia~\cite{FHT-1}, we call
\[
  \mu_X=\E X,\qquad
  \kappa_X=\log_\otimes\mu_X
      =\sum_{k\ge1}\frac{(-1)^{k+1}}{k}(\mu_X-1)^k
\]
the \emph{expected signature} and the \emph{signature cumulant},
respectively. The expectation is taken coefficientwise. Since
\(\pi_0\mu_X=1\), the logarithm involves only finitely many terms at
each level. Its inverse is the tensor exponential
\(\exp_\otimes A=\sum_{k\ge0}A^k/k!\) on series with \(A_0=0\).
For arbitrary \(A\in T(V)\) this exponential is also well defined,
by factoring out \(e^{A_0}\).

\paragraph{Degree in Lie polynomials.}
The algebra \(L\) is the free real Lie algebra on \(V\), and \(T(V)\)
is its universal enveloping algebra~\cite{Reutenauer}.
The Poincar\'e--Birkhoff--Witt (PBW) filtration is given by
\[
 \F_k=(\R1+L)^k
   =\operatorname{span}\{U_1\cdots U_j:0\le j\le k,\ U_i\in L\},
 \qquad k\ge0 ,
\]
where the empty product is \(1\). For \(A\ne0\) the least \(k\)
with \(A\in\F_k\) is its PBW degree. We put \(\deg_{\PBW}0=-\infty\).
Thus each nonzero Lie polynomial has PBW degree one, whatever its
tensor degree.

Conjecture~1 in the authors' paper~\cite{CFRL} asserts that every polynomial signature cumulant
belongs to
\(L+LL\), the span of Lie polynomials and their pairwise products.
We prove this and show that the quadratic part can be written as
a sum of squares of Lie polynomials.

\begin{theorem}\label{thm:main}
Let \(V\) be finite-dimensional over \(\R\), and let \(X\) be a
measurable \(T((V))\)-valued random variable on a probability space.
Suppose \(X\) is grouplike almost surely, every word coefficient of
\(X\) is integrable, and \(A\in T(V)\) satisfies
\[
                         \E X=\exp_\otimes A
\]
coefficientwise. Then for some integer \(r\ge0\) there exist
\(H_0,H_1,\ldots,H_r\in L\) such that
\begin{equation}\label{eq:squares}
                 A=H_0+\frac12\sum_{j=1}^r H_j^2 .
\end{equation}
In particular, \(\deg_{\PBW} A\le2\).
\end{theorem}

At a word \(w\) the hypothesis reads
\(\E X_w=\sum_{k\ge0}(A^k)_w/k!\), with absolute convergence
by \eqref{eq:majorant} below.
Taking scalar terms gives \(e^{A_0}=1\), hence \(A_0=0\) and
\(A=\kappa_X\). This proves the theorem for \(V=0\), so we may assume
\(a=\dim V\ge1\). The squares in \eqref{eq:squares} use concatenation.
In Section~\ref{sec:law} we interpret \(H_0\) and the \(H_j\) as the
drift and diffusion directions of a Stratonovich equation.

\paragraph{An example.}
In dimension at least two take \(H=[e_1,e_2]\) and a standard normal
random variable \(Z\). Since \(H\) is primitive,
\(X=\exp_\otimes(ZH)\) is grouplike. Each coefficient is a polynomial
in \(Z\), and the Gaussian moments give
\[
  \E X=\exp_\otimes\!\left(\tfrac12 H^2\right),\qquad
  \kappa_X=\tfrac12 H^2,\qquad
  \E[\log_\otimes X]=0 .
\]
Here \(\kappa_X\) has tensor degree four and PBW degree two, since
\(\Delta(H^2)\) contains the mixed term \(2H\otimes H\).
The first level vanishes, while \(\pi_2 X=ZH\) is random.
The same construction gives tensor degree \(2h\) for every \(h\ge1\): take \(H\) to be the result of bracketing \(e_2\) successively on
the left with \(h-1\) copies of \(e_1\), so the coefficient of
\(e_1^{h-1}e_2\) in \(H\) is \(1\).

\paragraph{Strategy of proof.}
Scalar evaluations annihilate every bracket. We therefore develop \(X\)
into matrices and compare the first and second moments of the resulting
random matrix. Sections~\ref{sec:eval} and~\ref{sec:exact} turn this
comparison into a spectral inequality valid at each finite matrix size.

We then let each generator act by a sum over \(n\) tensor factors.
A Lie polynomial still acts by a sum, whereas a product of \(m\) Lie
polynomials can grow as \(n^m\). A second, slower dilation separates
tensor degrees within the highest PBW component. To pass to the limit
in the spectral inequality we need estimates uniform in matrix size.
Sections~\ref{sec:upper} and~\ref{sec:lower} obtain them from empirical
means and a mixture of product states.

Section~\ref{sec:degrees} constructs the matrices on a single tensor
factor. We choose them so that the set of joint expectations is
stable under contractions up to a prescribed factor \(\eta>1\).
More precisely, multiplying all coordinates of tensor degree \(h\)
by the same \(c_h\in[0,1]\) sends this set into its dilation by
\(\eta\), simultaneously for all choices of the \(c_h\).
Sections~\ref{sec:symbol} and~\ref{sec:exclude} use complex dilations
to rule out PBW degrees above two.
Section~\ref{sec:quadratic} proves positivity of the quadratic term.


\paragraph{Related literature.}
This manuscript relates directly to our work~\cite{CFRL}, where we stated the conjecture and proved it in special cases.
The conjecture was also stated in \cite{MFO} in 2025 and in talks of the 2nd author in 2024.
Related AI assisted material can be found in~\cite{Bronder} and another AI generated proof was announced in~\cite{Correia}.

\paragraph{Formalisation.}
The accompanying Lean~4 development proves Theorem~\ref{thm:main}
in the namespace \texttt{Marcinkiewicz} under the name
\texttt{polynomial\_signature\_cumulant}.
The Lean development was carried out using Codex with different versions of GPT-6 and higher.
The stochastic
realisation in Corollary~\ref{cor:law} is a separate consequence not currently formalised.

\paragraph{AI Use Statement.}
The main result in this note was generated by ChatGPT Astra 6 Pro on 15 November 2026 after we gave an early version of our arXiv paper \cite{CFRL}.
The method in this manuscript in particular builds on the spectral method we developed in \cite{CFRL}.
To first have a manuscript written with no essential AI assistance and to give us time to digest the complete AI assisted proof, we decided not to include it in \cite{CFRL}.

\paragraph{Acknowledgements.} The authors acknowledge funding by the Deutsche
Forschungsgemeinschaft (DFG, German Research Foundation) - CRC/TRR 388
``Rough Analysis, Stochastic Dynamics and Related Fields'' - Project ID
516748464.
I.C. acknowledges support from the European Research Council (ERC) via the Starting Grant SQGT 101116964.

\section{Shuffle identities and matrix developments}\label{sec:eval}

Expanding the coproduct of a word amounts to assigning each letter
to one of two subwords, preserving the order within each. Thus for
\(x_0=1\) grouplikeness is equivalent to the shuffle identities
\begin{equation}\label{eq:shuffle}
                 x_u x_v=\sum_{w\in u\shuffle v}x_w ,
\end{equation}
where \(u\shuffle v\) lists all interleavings, with one occurrence per
assignment. For example, \(x_i^2=2x_{ii}\).

Let \(d\ge1\). A real linear map \(N\colon V\to M_d(\C)\)
extends uniquely to a unital algebra homomorphism on \(T(V)\).
For a word \(w=i_1\cdots i_j\) put \(N(w)=N(e_{i_1})\cdots N(e_{i_j})\),
with \(N(\varnothing)=I\). Whenever \(\sum_w|x_w|\|N(w)\|<\infty\),
we write \(N(x)=\sum_w x_wN(w)\) for the corresponding
\emph{matrix development}. For grouplike series the case of
skew-Hermitian generators leads to the unitary developments used to
study characteristic functions of random signatures~\cite{IlyaLyons}.
We prove unitarity under our hypotheses below.

To compute second moments we also develop \(X\) into linear maps on
matrices. Define the real algebra homomorphism
\(\D_N\colon T(V)\to\End_{\C}(M_d(\C))\) on generators by
\[
             \D_N(v)(T)=N(v)T+TN(v)^*,\qquad v\in V.
\]
We use the same convention for evaluating \(\D_N\) on series.
Matrix norms are operator norms and maps on
matrices carry the corresponding induced norm. The adjoint of a map
on matrices is taken with respect to the Hilbert--Schmidt inner
product \(\Tr(S^*T)\). For \(P\in T(V)\) the coproduct gives
\begin{equation}\label{eq:action}
 \D_N(P)(T)=\sum_{(P)}N(P_{(1)})T N(P_{(2)})^*,
 \qquad \Delta P=\sum_{(P)}P_{(1)}\otimes P_{(2)} .
\end{equation}
Indeed, the right side is multiplicative as a map into endomorphisms
and agrees on generators. Since every \(H\in L\) is primitive,
\(\D_N(H)(T)=N(H)T+TN(H)^*\).

The next lemma shows why no additional integrability assumption is
needed for these developments. The estimate uses the shuffle square,
as in the proof of \cite[Lemma~4.2]{CFRL}.

\begin{lemma}[First and second moments]\label{lem:integrability}
Under the hypotheses of Theorem~\ref{thm:main}, for every \(N\) the
word series for \(Y=N(X)\) converges absolutely almost surely and
\(Y\) is square-integrable. For every matrix \(T\),
\begin{equation}\label{eq:means}
              \E Y=e^{N(A)},\qquad
              \E[YTY^*]=e^{\D_N(A)}(T).
\end{equation}
If all \(N(v)\) are skew-Hermitian, then \(Y\) is unitary almost surely.
\end{lemma}

\begin{proof}
Write \(m=\E X\). For \(t>0\) put
\[
  \ell_j(x)=\sum_{|w|=j}|x_w|,\qquad
  \|x\|_t=\sum_{j\ge0}t^j\ell_j(x)\in[0,\infty].
\]
For tensor polynomials the triangle inequality for concatenation
gives \(\|xy\|_t\le\|x\|_t\|y\|_t\). Hence
\begin{equation}\label{eq:majorant}
 \|m\|_t\le\sum_{k\ge0}\frac{\|A^k\|_t}{k!}
          \le\exp(\|A\|_t)<\infty .
\end{equation}
For each word \(w\) of length \(j\), \eqref{eq:shuffle} expresses
\(X_w^2\) as a finite sum of integrable coordinates. Taking expectations
\emph{before} estimating the sum gives
\[
  \E X_w^2=\sum_{u\in w\shuffle w}m_u
       \le\binom{2j}{j}\ell_{2j}(m).
\]
There are \(a^j\) words of length \(j\), so the triangle inequality in
\(L^2\) gives
\[
 \|\ell_j(X)\|_{L^2}\le (2a)^j \ell_{2j}(m)^{1/2}.
\]
For \(R>(2at)^2\), Cauchy--Schwarz yields
\[
 \sum_j t^j\|\ell_j(X)\|_{L^2}
 \le \left(\sum_j R^j \ell_{2j}(m)\right)^{1/2}
      \left(\sum_j ((2at)^2/R)^j\right)^{1/2}<\infty
\]
by \eqref{eq:majorant} at \(\sqrt R\). Consequently \(\|X\|_t\)
is finite almost surely and belongs to \(L^2\).

Let \(M=\max_i\|N(e_i)\|\) and choose \(t>2M\). For a word \(w\)
of length \(j\), submultiplicativity gives
\(\|N(w)\|\le M^j\) and \(\|\D_N(w)\|\le(2M)^j\).
The absolute sums for both developments are therefore bounded by
\(\|X\|_t\), so both series converge absolutely almost surely and in
\(L^2\).

To sum \eqref{eq:action}, write \(w_J\) for the subword in the
positions \(J\) of \(w\), in their original order. We have
\[
 \sum_w |X_w|\!\!\sum_{J\subseteq\{1,\ldots,|w|\}}\!\!
 \|N(w_J)T N(w_{J^c})^*\|
 \le\|T\|\sum_{j\ge0}(2M)^j\ell_j(X)
 \le\|T\|\|X\|_t .
\]
We may therefore group terms by the pair of subwords.
By \eqref{eq:shuffle} the result is
\[
  \D_N(X)(T)=\sum_{u,v}X_uX_v\,N(u)T N(v)^*=YTY^*
  \quad\text{almost surely}.
\]
Taking expectations term by term gives \(N(m)\) and \(\D_N(m)(T)\)
for the two expectations in \eqref{eq:means}. By \eqref{eq:majorant}
we may sum first over words in each power of \(A\), proving
\eqref{eq:means}.

If \(N(v)\) is skew-Hermitian for every \(v\), then
\(\D_N(v)(I)=0\), so every nonempty word annihilates \(I\).
Consequently \(YY^*=\D_N(X)(I)=I\) almost surely.
\end{proof}

\section{The exact matrix inequality}\label{sec:exact}

For a linear operator \(B\) on a nonzero finite-dimensional complex
space, write \(\Spec B\) for its spectrum. Its spectral abscissa and
spectral radius are
\[
 s(B)=\max_{z\in\Spec B}\Re z,\qquad
 \rho_{\mathrm{sp}}(B)=\max_{z\in\Spec B}|z| .
\]
For Hermitian \(B\) we write \(\lambda_{\max}(B)\) for its largest
eigenvalue.

Suppose \(X,A\) are as in Theorem~\ref{thm:main}. To motivate
the comparison, take a real linear map \(z\colon V\to\C\) and write
\(P(z)=z(A)\) for its multiplicative extension evaluated at \(A\).
Shuffling \(k\) copies of \(z\) gives
\(z(\pi_1 X)^k=k!\,z^{\otimes k}(\pi_k X)\), so that
\(z(X)=\exp(z(\pi_1 X))\) almost surely. By \eqref{eq:means} and
Cauchy--Schwarz,
\[
  e^{2\Re P(z)}
    =\big|\E e^{z(\pi_1 X)}\big|^2
    \le\E e^{2\Re z(\pi_1 X)}=e^{P(2\Re z)} .
\]
Thus \(2\Re P(z)\le P(2\Re z)\). We seek a matrix version that still
retains information about brackets.

For the leading component under a weighted dilation, a spectral
comparison was obtained in \cite[Lemma~4.2]{CFRL}. See also
\cite[Lemma~2.1]{Bronder} for limits along curves of matrix
evaluations. We will need an inequality for \(A\) itself, before
taking any limit, since the matrix dimension will grow with the
dilation parameter.

We use the usual order on Hermitian matrices, with \(T\ge0\)
meaning positive semidefinite. A complex linear map on \(M_d(\C)\)
is \emph{positive} if it preserves this cone. We first give the
finite-dimensional Perron--Frobenius argument that we will need.

\begin{lemma}[Positive eigenmatrix]\label{lem:positive-eigenmatrix}
If \(F\) is positive and \(\rho_{\mathrm{sp}}(F)>0\), there is a matrix \(T\ge0\)
with \(\Tr T=1\) and \(F(T)=\rho_{\mathrm{sp}}(F)T\).
\end{lemma}

\begin{proof}
After rescaling, suppose that \(\rho_{\mathrm{sp}}(F)=1\). For any positive map
\(G\) we have \(\|G\|\le4\|G(I)\|\). Indeed, each matrix of norm at
most one is a linear combination, with coefficients \(1,-1,\ii,-\ii\),
of four positive contractions, obtained by taking the positive and
negative parts of its Hermitian real and imaginary parts. The image
of each contraction lies between \(0\) and \(G(I)\). Consequently
\[
  1=\rho_{\mathrm{sp}}(F^k)\le\|F^k\|\le4\|F^k(I)\|\le4\Tr(F^k(I)).
\]
For \(0<t<1\), the spectral radius formula gives norm convergence of
\[
  Y_t=\sum_{k\ge0}t^k F^k(I)=I+tF(Y_t).
\]
Thus \(Y_t\ge0\) and \(\Tr Y_t\ge 1/(4(1-t))\). The positive
trace-one matrices form a compact set. Along a sequence \(t\uparrow1\)
the matrices \(Y_t/\Tr Y_t\) converge to some \(T\) in this set.
Dividing the equation for \(Y_t\) by its trace and passing to the
limit gives \(T=F(T)\).
\end{proof}

\begin{proposition}[Exact spectral inequality]\label{prop:exact}
Under the hypotheses of Theorem~\ref{thm:main}, let
\(N:V\to M_d(\C)\) be real linear, \(d\ge1\), and put
\(B=N(A)\), \(C=\mathcal D_N(A)\). Then \(C^*(I)\) is Hermitian and
\begin{equation}\label{eq:exact}
                2s(B)\le s(C)\le\lambda_{\max}(C^*(I)).
\end{equation}
\end{proposition}

\begin{proof}
Put \(Y=N(X)\). By Lemma~\ref{lem:integrability},
\[
    M:=\E Y=e^B,\qquad F(T):=\E[ YTY^* ]=e^C(T).
\]
For every \(T\ge0\), centring at the mean gives
\[
    F(T)-MTM^*=\E[(Y-M)T(Y-M)^*]\ge0.
\]
Since \(F\) preserves order, iteration starting at \(I\) yields
\(M^k(M^k)^*\le F^k(I)\). Hence
\[
    \|M^k\|^2\le\|F^k(I)\|\le\|F^k\|.
\]
Taking \(k\)-th roots and passing to the limit gives
\(\rho_{\mathrm{sp}}(M)^2\le\rho_{\mathrm{sp}}(F)\). Spectral mapping now gives the first
inequality in \eqref{eq:exact}.

For the upper bound we need to pass from an eigenmatrix of the
exponential to one of its generator. Positivity of \(e^C\) alone
leaves open the possibility that distinct eigenvalues of \(C\)
have the same exponential. We vary the evaluation to avoid these
coincidences. For \(r\in\R\) set
\[
    C_r=\mathcal D_{rN}(A),\qquad H_r=C_r^*(I).
\]
The generator maps \(T\mapsto r\bigl(N(v)T+TN(v)^*\bigr)\) commute with
\(T\mapsto T^*\), and so do their compositions and real linear
combinations. Thus \(C_r(T^*)=C_r(T)^*\), and the spectrum of
\(C_r\) is invariant under conjugation. The functional
\(T\mapsto\Tr(C_r(T))\) is real on Hermitian matrices, so its
Hilbert--Schmidt representative \(H_r\) is Hermitian and
\begin{equation}\label{eq:trace-dual}
    \Tr(C_r(T))=\Tr(H_rT) \qquad(T\in M_d(\C)).
\end{equation}

By Lemma~\ref{lem:integrability}, \(e^{C_r}\) is positive for every
real \(r\). Here we vary the generators of the development. We make
no assumption on the positivity of \(e^{tC}\) for \(0<t<1\).

To see where coincidences can occur, list the eigenvalues
\(\lambda_1(r),\ldots,\lambda_{d^2}(r)\) of \(C_r\) with multiplicity.
For each nonzero integer \(k\), consider
\[
  p_k(r)=\prod_{i,j=1}^{d^2}
       \big(\lambda_i(r)-\lambda_j(r)-2\pi\ii k\big).
\]
This is symmetric in the eigenvalues, hence a polynomial in the
coefficients of the characteristic polynomial. These coefficients
are polynomial in \(r\) since the entries of \(C_r\) are.
Moreover \(C_0=0\) since \(A_0=0\), so \(p_k(0)\ne0\).
Each \(p_k\) has only finitely many real zeros. Outside the union
of these countably many finite sets, the exponential is injective
on \(\Spec C_r\).

Fix such an \(r\). The spectral radius of \(e^{C_r}\) is \(e^{s(C_r)}>0\),
so Lemma~\ref{lem:positive-eigenmatrix} gives a positive trace-one
matrix \(T\) with \(e^{C_r}(T)=e^{s(C_r)}T\). By spectral mapping
there is a unique \(c\in\Spec C_r\) with \(e^c=e^{s(C_r)}\).
Its conjugate has the same exponential, so \(c\) is real and equals
\(s(C_r)\). On the eigenspace of \(e^{C_r}\) for \(e^c\), the
operator \(C_r\) acts as \(c\Id+D\) with \(D\) nilpotent. Indeed
this space is \(C_r\)-invariant and \(c\) is the only possible
eigenvalue of the restriction. Since \(e^D=\Id\) and
\(e^D-\Id=D(\Id+D/2!+\cdots)\) with the second factor invertible,
\(D=0\). It follows from \eqref{eq:trace-dual} that
\[
    s(C_r)=\Tr(C_r(T))=\Tr(H_rT)\le\lambda_{\max}(H_r).
\]
In fixed dimension the roots of a monic polynomial vary continuously
as a multiset with its coefficients. Both sides are therefore
continuous in \(r\), and the inequality extends from the dense set
of admissible parameters to \(r=1\).
\end{proof}

\begin{corollary}\label{cor:skew-sign}
Under the same hypotheses, if \(N(v)^*=-N(v)\) for all \(v\in V\),
then \(s(N(A))\le0\).
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:integrability}, \(Y=N(X)\) is unitary almost surely.
Taking spectral radii in \eqref{eq:means} gives
\[
    e^{s(N(A))}=\rho_{\mathrm{sp}}(\E Y)\le\|\E Y\|\le1 .
\]
\end{proof}

\section{Collective matrices and the upper spectral bound}\label{sec:upper}

We want to detect products of Lie polynomials by the growth of
their matrix developments. To this end we sum the actions of a
matrix over \(n\) tensor factors. These sums, called \emph{collective
matrices}, preserve Lie brackets. Their averages almost commute as
\(n\) grows. We show that, in the limit, the largest eigenvalue
of a symmetrised polynomial in these averages cannot exceed the
maximum of the polynomial over a fixed finite-dimensional set.

For \(Z\in M_d(\C)\), let \(Z^{(a)}\) act as \(Z\) on the \(a\)-th
factor of \((\C^d)^{\otimes n}\) and as the identity elsewhere. Put
\[
 J_n(Z)=\sum_{a=1}^n Z^{(a)},\qquad T_n(Z)=n^{-1}J_n(Z)
 \qquad(n\ge1).
\]
Operators on distinct factors commute. Hence
\begin{equation}\label{eq:collective}
 [J_n(Z),J_n(W)]=J_n([Z,W]),\qquad
 J_n(Z)^*=J_n(Z^*),\qquad \|T_n(Z)\|\le\|Z\|.
\end{equation}
In particular, \(J_n\) is a Lie homomorphism and
\([T_n(Z),T_n(W)]=n^{-1}T_n([Z,W])\).

\paragraph{The set of joint expectations.}
A \emph{density matrix} is a positive semidefinite matrix \(\rho\)
with trace one. We call the functional \(B\mapsto\Tr(\rho B)\) the
\emph{state} with density \(\rho\). For an \(r\)-tuple
\(Y=(Y_1,\ldots,Y_r)\) of Hermitian matrices in \(M_d(\C)\),
\(r\ge1\), put
\[
 \mathcal S_d=\{\rho\in M_d(\C):\rho\ge0,\ \Tr\rho=1\},\qquad
 x_Y(\rho)=\bigl(\Tr(\rho Y_i)\bigr)_{i=1}^r,\qquad
 K_Y=x_Y(\mathcal S_d)\subset\R^r.
\]
Thus \(K_Y\) records the simultaneous expectations of the \(Y_i\)
as the state varies. It is compact and convex as the image of
\(\mathcal S_d\) under a linear map. Its support function is
\begin{equation}\label{eq:state-support}
 h_{K_Y}(u)=\max_{x\in K_Y}u\cdot x
           =\lambda_{\max}\Bigl(\sum_i u_iY_i\Bigr).
\end{equation}
Indeed, a density matrix gives a convex combination of the eigenvalues
in an eigenbasis, and a rank-one projection attains the largest one.

\paragraph{Symmetric substitution.}
For a real polynomial \(p\) on \(\R^r\), denote by \(Q_n^Y(p)\) its
symmetric substitution at the matrices \(T_n(Y_i)\). Thus a monomial
\(x_{i_1}\cdots x_{i_k}\) gives the average of
\(T_n(Y_{i_{\sigma(1)}})\cdots T_n(Y_{i_{\sigma(k)}})\) over all
\(k!\) permutations, with the empty product equal to the identity.
Reversing the factors shows that \(Q_n^Y(p)\) is Hermitian.

\begin{lemma}[Upper spectral bound]\label{lem:upper}
For every Hermitian tuple \(Y\) and every real polynomial \(p\),
\begin{equation}\label{eq:upper}
 \limsup_{n\to\infty}\lambda_{\max}(Q_n^Y(p))\le\max_{x\in K_Y}p(x).
\end{equation}
In particular \(\limsup_n\|Q_n^Y(p)\|\le\max_{K_Y}|p|\).
\end{lemma}

\begin{proof}
The matrices \(Y_i\) need not commute. We realise them as first
moments of a single finite measurement and compare \(Q_n^Y(p)\)
with \(p\) evaluated at an ordinary empirical mean.

Set \(b=1+2\sum_i\|Y_i\|\). On the outcome set
\(\mathcal O=\{0\}\cup\{(i,\pm):1\le i\le r\}\), take the positive
matrices \(E_u\) and vectors \(z(u)\in\R^r\) given by
\[
 E_0=b^{-1}I,\quad z(0)=0,\qquad
 E_{i,\pm}=b^{-1}(\|Y_i\|I\pm Y_i),\quad
 z(i,\pm)=\pm(b/2)e_i.
\]
Here \(e_i\) denotes the \(i\)-th coordinate vector of \(\R^r\).
These matrices satisfy \(\sum_u E_u=I\) and \(\sum_u z_i(u)E_u=Y_i\).
For a string \(\mathbf u=(u_1,\ldots,u_n)\), put
\[
 E_{\mathbf u}=E_{u_1}\otimes\cdots\otimes E_{u_n},\qquad
 \bar z(\mathbf u)=\frac1n\sum_{a=1}^n z(u_a),\qquad
 M_n(f)=\sum_{\mathbf u\in\mathcal O^n}f(\bar z(\mathbf u))E_{\mathbf u}.
\]
Here \(f\) is any real-valued function on \(\R^r\). The map \(M_n\)
preserves order and sends the constant \(1\) to \(I\).
For a density matrix \(\sigma\) on \((\C^d)^{\otimes n}\), the numbers
\[
  \mathbb P_\sigma(\mathbf u)=\Tr(\sigma E_{\mathbf u}),
  \qquad \mathbf u\in\mathcal O^n ,
\]
are nonnegative and sum to one. Under this law,
\(\E_\sigma[f(\bar z)]=\Tr(\sigma M_n(f))\).
If \(\sigma=\rho^{\otimes n}\), the outcomes are independent with
common law \(u\mapsto\Tr(\rho E_u)\) and
\(\E_\sigma[\bar z]=x_Y(\rho)\). We need an upper bound uniform over
\emph{all} \(\sigma\), allowing dependent outcomes.

\smallskip
\noindent\emph{Comparison with the empirical mean.}
We claim that
\begin{equation}\label{eq:empirical-compression}
 \|Q_n^Y(p)-M_n(p)\|=O_{Y,p}(n^{-1}).
\end{equation}
For a monomial \(p=x_{i_1}\cdots x_{i_k}\), \(k\ge1\), expand
\(M_n(p)\) and the ordered product
\(T_n(Y_{i_1})\cdots T_n(Y_{i_k})\) as averages over the \(n^k\)
maps \(\alpha\colon\{1,\ldots,k\}\to\{1,\ldots,n\}\).
The map \(\alpha\) assigns the \(j\)-th letter to factor \(\alpha(j)\).
If \(\alpha\) is injective, the two contributions agree, since
\[
 \sum_{\mathbf u\in\mathcal O^n}
       \left(\prod_{j=1}^k z_{i_j}(u_{\alpha(j)})\right) E_{\mathbf u}
       =Y_{i_1}^{(\alpha(1))}\cdots Y_{i_k}^{(\alpha(k))}.
\]
Indeed, summing over an unused factor gives \(I\), and summing over
factor \(\alpha(j)\) gives \(Y_{i_j}\). For every \(\alpha\), including
noninjective maps, the expressions on both sides have norm at most
\(L_*^k\), where \(L_*=\max(1,\max_i\|Y_i\|,\max_{i,u}|z_i(u)|)\).
For the left side use positivity and \(\sum_{\mathbf u}E_{\mathbf u}=I\).

For any given pair of letters there are \(n^{k-1}\) assignments to
the same factor. Thus at most \(\binom{k}{2}n^{k-1}\) assignments
fail to be injective. Averaging over the orders of the letters gives
\[
 \|Q_n^Y(p)-M_n(p)\|\le\frac{2L_*^k}{n}\binom{k}{2}.
\]
Constants give equality \(Q_n^Y(1)=M_n(1)=I\), so linearity proves
\eqref{eq:empirical-compression}.

\smallskip
\noindent\emph{An exponential bound.}
It remains to show that empirical means outside any neighbourhood of
\(K_Y\) have vanishing weight in operator norm. Fix \(a\in\R^r\),
\(h=h_{K_Y}(a)\), and \(c>h\). Write \(y(u)=a\cdot z(u)\) and
\(R=\max_u|y(u)|\). By \eqref{eq:state-support},
\(\sum_u y(u)E_u\le hI\). For \(t>0\) with \(tR\le1\), the scalar
inequality \(e^s\le1+s+s^2\) for \(|s|\le1\) gives
\[
 0\le\sum_u e^{t y(u)}E_u
 \le (1+th+t^2R^2)I\le e^{th+t^2R^2}I.
\]
Using the exponential Markov bound on the indicator and factoring
the exponential over the \(n\) tensor factors gives
\[
 0\le M_n(\mathbf1_{\{x:a\cdot x\ge c\}})
 \le e^{-ntc}\Bigl(\sum_u e^{t y(u)}E_u\Bigr)^{\otimes n}
 \le e^{n(t(h-c)+t^2R^2)}I .
\]
For \(t\) sufficiently small the bound decays exponentially.
The factorisation used here is that of \(E_{\mathbf u}\), so no
independence under \(\mathbb P_\sigma\) is required.

All empirical means lie in the compact convex hull \(C\) of the
vectors \(z(u)\). Put \(m=\max_{K_Y}p\). For \(\varepsilon>0\), the
compact set \(F=\{x\in C:p(x)\ge m+\varepsilon\}\) is disjoint from
\(K_Y\). Strict separation and compactness give a finite cover of \(F\)
by open half-spaces \(a\cdot x>c\) with \(c>h_{K_Y}(a)\). The preceding
estimate and positivity give \(\|M_n(\mathbf1_F)\|\to0\).
On \(C\) we have \(p\le m+\varepsilon+B\mathbf1_F\) for some
\(B\ge0\), so
\[
 M_n(p)\le (m+\varepsilon+B\|M_n(\mathbf1_F)\|)I.
\]
Now use \eqref{eq:empirical-compression} and let \(\varepsilon\)
decrease to zero. Applying \eqref{eq:upper} also to \(-p\) gives
the norm bound.
\end{proof}

\section{Weighted traces and the spectral endpoint}\label{sec:lower}

For the Hermitian matrix \(Q_n^Y(p)\), we can reverse the bound in
\eqref{eq:upper} by testing against a product state
\(\rho^{\otimes n}\) for which \(p(x_Y(\rho))\) is maximal, as the
moment calculation below shows. Our developments also contain terms
of lower order. After rescaling, these terms tend to zero in operator
norm but may destroy normality. A Rayleigh quotient then need no
longer give a lower bound for the spectral abscissa. We recover such
a bound from moments taken against a density matrix that commutes
with the development.

To see why the choice of density matters, consider the normalised
trace on the tensor power, corresponding to the product density
\((I/d)^{\otimes n}\). In this state the variance of \(T_n(Y_i)\) is
\[
 \frac1n\left(\frac{\Tr(Y_i^2)}d-
                    \left(\frac{\Tr Y_i}d\right)^2\right).
\]
Thus the normalised trace sees only the point \(x_Y(I/d)\) in the
limit. We need moments that detect the whole set \(K_Y\).

Choose a probability measure \(\nu\) on \(\mathcal S_d\) of full
support, invariant under unitary conjugation. For example, give the
terms of a dense sequence masses \(2^{-j}\), \(j\ge1\), and conjugate
a sample by an independent Haar-distributed matrix in the unitary
group \(U(d)\). This produces the required
invariance. For every fixed unitary the preimage of a nonempty
relatively open set is again nonempty and relatively open, so the
averaged measure has full support. Put
\begin{equation}\label{eq:weight}
 W_n=\int_{\mathcal S_d}\rho^{\otimes n}\,d\nu(\rho),\qquad
 \tau_n(B)=\Tr(W_n B).
\end{equation}
Then \(W_n\ge0\), \(\Tr W_n=1\), and
\(|\tau_n(B)|\le\|B\|\).

Equivalently, we first draw \(\rho\) with law \(\nu\) and use the
\emph{same} density on all \(n\) factors. For the measurement of
Section~\ref{sec:upper}, the outcomes are then conditionally i.i.d.\
given \(\rho\), with conditional mean \(x_Y(\rho)\) for the vectors
\(z(u)\). The law of this conditional mean is the pushforward
\((x_Y)_*\nu\). It has support \(K_Y\) by continuity of \(x_Y\)
and full support of \(\nu\). Unitary invariance will give the
commutation needed to recover spectral information from the moments.

\begin{lemma}[Moments of the mixture]\label{lem:moments}
The matrix \(W_n\) commutes with \(J_n(Z)\) for every \(Z\in M_d(\C)\).
For every real polynomial \(p\) and every integer \(k\ge0\),
\begin{equation}\label{eq:moments}
 \lim_{n\to\infty}\tau_n\bigl(Q_n^Y(p)^k\bigr)
     =\int_{\mathcal S_d}p(x_Y(\rho))^k\,d\nu(\rho).
\end{equation}
\end{lemma}

\begin{proof}
Invariance in \eqref{eq:weight} gives commutation with \(U^{\otimes n}\)
for each unitary \(U\). For skew-Hermitian \(Z\), differentiate
\((e^{tZ})^{\otimes n}=e^{tJ_n(Z)}\) at zero. Complex linearity gives
the assertion for arbitrary \(Z\).

Fix \(\rho\) and put \(\varphi_n(B)=\Tr(\rho^{\otimes n}B)\).
For \(Z_1,\ldots,Z_\ell\in M_d(\C)\) expand
\(T_n(Z_1)\cdots T_n(Z_\ell)\) over assignments to tensor factors
as in the proof of \eqref{eq:empirical-compression}. On distinct
factors the product state factorises, giving \(\prod_j\Tr(\rho Z_j)\).
Each remaining term has expectation bounded in modulus by
\(\prod_j\|Z_j\|\). The same count therefore gives
\[
 \left|\varphi_n\bigl(T_n(Z_1)\cdots T_n(Z_\ell)\bigr)
                  -\prod_{j=1}^\ell\Tr(\rho Z_j)\right|
 \le\frac{2}{n}\binom{\ell}{2}\prod_{j=1}^\ell\|Z_j\| .
\]
This bound is uniform in \(\rho\). For fixed \(k\), expand
\(Q_n^Y(p)^k\) into such ordered products and integrate with respect
to \(\nu\) to obtain \eqref{eq:moments}.
\end{proof}

A second consequence of commutation will turn moments into information
about eigenvalues. If \(BW_n=W_nB\), then for every integer \(k\ge1\)
\begin{equation}\label{eq:commuting-trace}
          |\tau_n(B^k)|\le\max_{z\in\Spec B}|z|^k .
\end{equation}
Indeed, restrict \(B\) to each eigenspace of \(W_n\). On that space
the weight is scalar, and the trace of the power is the sum of the
powers of the eigenvalues with algebraic multiplicity. The resulting
weights are nonnegative and sum to one. This argument allows
nontrivial Jordan blocks.

\begin{proposition}[Spectral limit for collective matrices]\label{prop:limit}
Let \(Y\) be a tuple of Hermitian matrices, \(p\) a real polynomial
on \(\R^r\), and \(\alpha\in\C\).
Let \(E_n\) be complex matrices on the tensor powers satisfying
\(\|E_n\|\to0\) and \(E_nW_n=W_nE_n\). Then
\begin{equation}\label{eq:limit}
 s\bigl(\alpha Q_n^Y(p)+E_n\bigr)
       \longrightarrow \max_{x\in K_Y}\Re\bigl(\alpha p(x)\bigr).
\end{equation}
The same assertion holds along any sequence of tensor sizes tending
to infinity, with the errors indexed along that sequence.
\end{proposition}

\begin{proof}
Write \(Q_n=Q_n^Y(p)\), \(B_n=\alpha Q_n+E_n\), \(a=\Re\alpha\)
and \(M=\max_{K_Y}ap\). Every eigenvalue \(z\) of \(B_n\) has the
form
\begin{equation}\label{eq:rayleigh}
 z=\alpha t+e,\qquad t=\langle v,Q_n v\rangle\in\R,\qquad
 |e|\le\|E_n\|
\end{equation}
for a unit eigenvector \(v\). Thus
\(s(B_n)\le\lambda_{\max}(Q_n^Y(ap))+\|E_n\|\), which gives the
upper bound by Lemma~\ref{lem:upper}. If \(a=0\),
\eqref{eq:rayleigh} already proves the limit.

Suppose \(a\ne0\). We want a large modulus detected by
\eqref{eq:commuting-trace} to imply a large real part for an eigenvalue
of \(B_n\). Multiplying by \(\beta=a/\alpha\) sends \(\alpha t\)
to its real part \(at\). We then shift this real interval into
\((0,\infty)\). Choose \(s_0>0\) so
large that \(s_0+at>0\) for all \(|t|\le\sup_n\|Q_n\|+\max_{K_Y}|p|\).
We use the affine transformation
\[
                 D_n=s_0 I+\beta B_n
                     =s_0 I+aQ_n+\beta E_n .
\]
Since \(\sup_n\|Q_n\|<\infty\) by \eqref{eq:collective} and
\(\|E_n\|\to0\), telescoping the difference of powers gives
\(\|D_n^k-(s_0I+aQ_n)^k\|\to0\) for each \emph{fixed} \(k\).
Lemma~\ref{lem:moments} therefore implies
\[
 \tau_n(D_n^k)\longrightarrow
               \int_{\mathcal S_d}(s_0+a p(x_Y(\rho)))^k\,d\nu(\rho).
\]
To obtain the lower bound we now choose a single moment order,
independent of \(n\). Fix \(0<u<v<s_0+M\). The set where
\(s_0+a p(x_Y(\rho))>v\) has positive measure \(\delta\), by
continuity and full support. Choose \(k\ge1\) with
\(\delta v^k>u^k\). Then \(|\tau_n(D_n^k)|>u^k\) for all large \(n\).
Since \(W_n\) commutes with \(Q_n\) and \(E_n\), we may apply
\eqref{eq:commuting-trace} to \(D_n\). Some \(z\in\Spec B_n\)
therefore satisfies \(|s_0+\beta z|>u\). By \eqref{eq:rayleigh},
\[
 u<|s_0+\beta z|
 \le s_0+at+|\beta|\,\|E_n\|
 \le s_0+\Re z+(1+|\beta|)\|E_n\|.
\]
It follows that \(\liminf_n s(B_n)\ge u-s_0\). Let \(u\) increase to
\(s_0+M\). All estimates used here hold along the indicated sequences
of tensor sizes as well.
\end{proof}

In the applications, \(E_n\) will belong to the algebra generated by
the \(J_n(Z)\). Lemma~\ref{lem:moments} gives the required commutation
for this entire algebra.

\section{Separation and contraction by tensor degree}
\label{sec:degrees}

We now choose the matrices on a single tensor factor. Given linearly
independent \(H_1,\ldots,H_r\in L(V)\), we seek a real skew-symmetric
evaluation \(F\) for which the Hermitian matrices
\[
                  Y_j=-\ii F(H_j),\qquad 1\le j\le r,
\]
have a joint expectation set \(K_Y\) containing a neighbourhood of zero.
When the \(H_j\) are homogeneous, we will also control how \(K_Y\)
changes under separate dilations of the different tensor degrees.

\begin{lemma}[Separation by skew shifts]\label{lem:separate}
Let \(H_1,\ldots,H_r\) be linearly independent Lie polynomials,
possibly inhomogeneous. There are \(d\ge1\) and a real linear map
\(F:V\to M_d(\R)\) with skew-symmetric values such that the \(Y_j\)
are linearly independent over \(\R\). The set \(K_Y\) is centrally
symmetric about zero and contains a neighbourhood of zero in \(\R^r\).
\end{lemma}

\begin{proof}
In the fixed basis of \(V\) choose a nonnegative integer \(\ell\)
bounding the word lengths in all the \(H_j\). Take a real Euclidean
space with orthonormal basis \((\delta_w)_{|w|\le\ell}\) indexed by
words, including the empty word. For a letter \(i\), set
\(S_i\delta_w=\delta_{iw}\) if \(|w|<\ell\) and \(S_i\delta_w=0\)
otherwise. Put \(F(e_i)=S_i-S_i^{\mathsf T}\) and extend
multiplicatively to \(T(V)\).

For a word \(w=a_1\cdots a_k\) of length \(k\le \ell\), the projection
of \(F(w)\delta_{\varnothing}\) onto the span of words of length
\(k\) is \(\delta_w\). Indeed, only the product of the \(k\) forward
shifts reaches level \(k\), since
each transpose deletes a letter or gives zero. Shorter words cannot
reach this level either. Applying this observation at the highest
nonzero degree of any polynomial of degree at most \(\ell\) proves
injectivity on that whole space. In particular the \(F(H_j)\) are
independent, and they are skew-symmetric since real skew-symmetric
matrices are closed under commutators.

Each \(Y_j\) is Hermitian with \(Y_j^{\mathsf T}=-Y_j\). For any
\(a\in\R^r\), the matrix \(Y(a)=\sum_j a_jY_j\) therefore has the
same spectrum as its negative, by invariance under transposition.
Consequently the support function of \(K_Y\) is
\begin{equation}\label{eq:skew-support}
 h_{K_Y}(a):=\max_{x\in K_Y} a\cdot x
     =\lambda_{\max}(Y(a))=\|Y(a)\|.
\end{equation}
This is a norm by independence. It dominates a positive multiple of
the Euclidean norm by finite dimensionality. Since a compact convex
set is determined by its supporting half-spaces, evenness gives
central symmetry and the lower bound gives a ball about zero.
\end{proof}

In Section~\ref{sec:exclude} we will need to control
\(q((c_{h_j}x_j)_j)\) for a homogeneous polynomial \(q\) and scalars
\(0\le c_h\le1\), where \(h_j\) is the tensor degree of \(H_j\).
Even for a nonnegative polynomial, shrinking some coordinates can
increase its value. Instead we control the image of the whole set
\(K_Y\) under these contractions. The next construction uses a
finite tensor product to build a \emph{single} evaluation \(F\).
Once chosen, \(F\) and its dimension \(d\) stay fixed as \(n\) tends
to infinity in the spectral estimates of
Sections~\ref{sec:upper} and~\ref{sec:lower}.

\begin{lemma}[Contraction by tensor degree]\label{lem:contract}
Suppose in addition that each \(H_j\) is homogeneous of tensor degree
\(h_j\). Given \(\eta>1\), one can choose \(F\) in
Lemma~\ref{lem:separate} so that, simultaneously for all choices of
\(0\le c_h\le1\),
\begin{equation}\label{eq:degree-contraction}
          C K_Y\subseteq\eta K_Y,\qquad
          (Cx)_j=c_{h_j}x_j .
\end{equation}
\end{lemma}

\begin{proof}
Start with the evaluation \(F_0\) from Lemma~\ref{lem:separate} and
write \(Y_j^0=-\ii F_0(H_j)\). Choose a positive integer \(q\)
larger than all the \(h_j\). We will realise a support function close
to a sum of norms, one for each degree. To do so, take an integer
\(B>q\) and, for \(0\le s<q\), use
\[
                  m_s=B^{q^2-s^2}
       \quad\text{tensor factors at scale}\quad t_s=B^{2s}.
\]
The choice of powers comes from completing the square. A term of
degree \(h\) acquires the total weight
\(m_st_s^h=B^{q^2+h^2-(s-h)^2}\), largest at \(s=h\).
On the tensor product of these copies of the original space put
\[
             F(v)=\sum_{s=0}^{q-1}\sum_{b=1}^{m_s}
                       t_s F_0(v)^{(s,b)},
\]
where the superscript inserts a matrix in factor \((s,b)\).
The values of \(F\) on \(V\) are again real skew-symmetric.
Matrices on distinct factors commute, so taking a bracket retains
only terms on the same factor. Iterating this observation and using
homogeneity gives
\[
                 Y_j=\sum_{s=0}^{q-1}\sum_{b=1}^{m_s}
                         t_s^{h_j}(Y_j^0)^{(s,b)}.
\]

For \(a\in\R^r\) set \(U_h=\sum_{j:h_j=h}a_jY_j^0\) for \(0\le h<q\).
The largest eigenvalue of a sum of Hermitian matrices acting on
separate factors is the sum of their largest eigenvalues, as witnessed
by a tensor product of maximising eigenvectors. Each individual
matrix here has symmetric spectrum. Thus
\begin{align*}
 h_{K_Y}(a)
   &=\sum_{s=0}^{q-1}m_s\Big\|\sum_{h=0}^{q-1}t_s^h U_h\Big\|\\
   &= B^{q^2}\sum_{s=0}^{q-1}
           \Big\|\sum_{h=0}^{q-1} B^{-(s-h)^2} U'_h\Big\|,
             \qquad U'_h=B^{h^2}U_h .
\end{align*}
The \(s=0\) term in the first line alone dominates
\(\|\sum_j a_jY_j^0\|\), so the new tuple is independent and
\(K_Y\) contains the original neighbourhood of zero.

Writing \(S=\sum_h\|U'_h\|\), we have
\[
 \Big\|\sum_h B^{-(s-h)^2}U'_h-U'_s\Big\|\le B^{-1}S,
 \qquad
 (1-q/B)S\le B^{-q^2}h_{K_Y}(a)\le(1+q/B)S .
\]
Replacing \(a\) by \(C^{\mathsf T}a\) replaces \(U'_h\) by \(c_hU'_h\),
so \(S\) can only decrease. It follows that
\[
    h_{C K_Y}(a)=h_{K_Y}(C^{\mathsf T}a)
       \le \frac{1+q/B}{1-q/B}\,h_{K_Y}(a).
\]
Choose \(B\) large enough for the ratio to be at most \(\eta\).
Comparison of supporting half-spaces proves
\eqref{eq:degree-contraction}.
\end{proof}

\section{The leading polynomial and its matrix inequality}\label{sec:symbol}

\subsection{Two degrees}\label{subsec:two-degrees}

For a tuple \(H=(H_1,\ldots,H_r)\) of Lie polynomials, let
\(\sym_H\) denote the linear map from real polynomials to \(T(V)\)
given on monomials by
\[
 \sym_H(x_{i_1}\cdots x_{i_k})
      =\frac1{k!}\sum_{\sigma\in S_k}
                   H_{i_{\sigma(1)}}\cdots H_{i_{\sigma(k)}} .
\]
An adjacent interchange in a product of \(k\) Lie factors changes
it by a product involving their bracket and the other \(k-2\)
factors. Thus any ordered product agrees with its symmetrisation
modulo \(\F_{k-1}\). In particular \(\F_k\) is spanned by
symmetrised products of at most \(k\) Lie factors.

Let \(A,X\) satisfy the hypotheses of Theorem~\ref{thm:main}.
We argue by contradiction in this section and the next. Suppose
\(A\notin\F_2\) and take the least \(m\) with \(A\in\F_m\).
Such an \(m\) exists since \(V\subset L\) generates \(T(V)\).
Brackets of homogeneous tensors add degrees, so
\(L\) is spanned by homogeneous Lie monomials and has a homogeneous
basis. Expand the products of length \(m\) in such a basis and
symmetrise. This gives
\begin{equation}\label{eq:leading}
 A=\sym_H p+P,\qquad P\in\F_{m-1},
\end{equation}
where the \(H_j\) are finitely many distinct basis elements of tensor
degrees \(h_j\ge1\) and \(p\) is homogeneous of ordinary degree \(m\).
Minimality of \(m\) implies \(p\ne0\).

We now select the highest tensor degree among the terms of
PBW degree \(m\). The remainder \(P\) may have larger tensor degree.
Give \(x_j\) weight \(h_j\). Write \(D\) for the largest weight of
a monomial of \(p\) with nonzero coefficient, and \(q\) for the sum
of the terms of this weight. Thus \(q\ne0\), \(D\ge m\), and
\begin{equation}\label{eq:two-degrees}
 q\bigl((u v^{h_j}x_j)_j\bigr)=u^m v^D q(x)
                         \qquad(u,v\in\R).
\end{equation}
Every variable occurring in \(q\) has \(h_j\le D-m+1\), since the
other \(m-1\) factors have positive weights. We retain all variables
of \(p\), including those absent from \(q\).
For example, if \(H_1=e_1\), \(H_2=[e_1,e_2]\) and
\(p=x_1^3+x_1x_2^2\), then both monomials have ordinary degree three,
but their weights are three and five. In this case \(q=x_1x_2^2\)
and \(D=5\).

\subsection{Collective evaluation at a complex phase}

Let \(F:V\to M_d(\C)\) be real linear with skew-Hermitian values.
Set \(Y_j=-\ii F(H_j)\) and \(K=K_Y\).
For \(n\ge1\), \(R\ge1\) and \(\theta\in\R\), evaluate the generators
by
\[
              N(v)=R e^{\ii\theta}J_n(F(v)).
\]
For a Lie polynomial \(U\) of homogeneous tensor degree \(h\),
the bracket identity in \eqref{eq:collective} gives
\begin{equation}\label{eq:lie-scaling}
            N(U)=R^h e^{\ii h\theta} J_n(F(U)).
\end{equation}
In particular, for \(Z_j=N(H_j)\) and \(S_j=Z_j+Z_j^*\),
\begin{equation}\label{eq:phases}
 Z_j=\ii n R^{h_j} e^{\ii h_j\theta}T_n(Y_j),\qquad
 S_j=-2nR^{h_j}\sin(h_j\theta)T_n(Y_j).
\end{equation}

The right side of \eqref{eq:exact} involves the action on both sides
of a matrix. Write \(\Gamma_N(B)=\D_N(B)^*(I)\) for the matrix
representing the trace
functional \(T\mapsto\Tr(\D_N(B)(T))\) as in \eqref{eq:trace-dual}.
Here \(B\) is any real tensor polynomial. For \(U\in L\) and
\(Z=N(U)\), cyclicity of trace gives the recursion
\begin{equation}\label{eq:dual-recurrence}
 \Gamma_N(1)=I,\qquad \Gamma_N(BU)=\Gamma_N(B)Z+Z^*\Gamma_N(B).
\end{equation}
In particular, for an ordered product of Lie factors,
\begin{equation}\label{eq:dual-norm}
        \|\Gamma_N(U_1\cdots U_k)\|\le 2^k\prod_{a=1}^k\|N(U_a)\|.
\end{equation}
These bounds use the matrix operator norm, in which \(\|I\|=1\)
at every tensor size. If the \(Z_j\) and their adjoints all commuted,
\eqref{eq:dual-recurrence} would give ordinary substitution at the
\(S_j\). In general, commuting two sums past one another introduces a
commutator in which only terms on the same tensor factor survive.
This saves one power of \(n\).

\begin{lemma}[Error in symmetric substitution]\label{lem:commutator}
For a monomial \(w=x_{i_1}\cdots x_{i_k}\) of degree \(k\ge1\) and
weight \(h=\sum_a h_{i_a}\), let \(\sym_S w\) be its symmetric
substitution at the \(S_j\). Then
\[
              \|\Gamma_N(\sym_H w)-\sym_S w\|
                   \le C_w n^{k-1}R^h ,
\]
where one may take
\(\displaystyle C_w=\binom{k}{2}\prod_{a=1}^k 2\|F(H_{i_a})\|\).
\end{lemma}

\begin{proof}
Equations \eqref{eq:collective} and \eqref{eq:lie-scaling} imply
\[
 \|Z_j\|\le nR^{h_j}\|F(H_j)\|,\qquad
 \|[Z_i^*,S_j]\|\le
           2nR^{h_i+h_j}\|[F(H_i),F(H_j)]\|.
\]
Indeed the adjoints are scalar multiples of the same collective
skew-Hermitian matrices. Set \(a_j=2\|F(H_j)\|\), so that
\(\|S_j\|\le nR^{h_j}a_j\) and
\(\|[Z_i^*,S_j]\|\le nR^{h_i+h_j}a_i a_j\).
Compare \eqref{eq:dual-recurrence} on the
ordered word with the product \(S_{i_1}\cdots S_{i_k}\).
Write \(U=\Gamma_N(H_{i_1}\cdots H_{i_{k-1}})\) and
\(V'=S_{i_1}\cdots S_{i_{k-1}}\) for the two expressions on the
first \(k-1\) letters. Appending \(i=i_k\) gives the difference
\[
  UZ_i+Z_i^*U-V'S_i
        =(U-V')Z_i+Z_i^*(U-V')+[Z_i^*,V'].
\]
The first two terms propagate the previous error with a factor
at most \(2\|Z_i\|\). Expanding the last commutator by the product
rule gives \(k-1\) terms, each with a single commutator and \(k-2\)
remaining factors. Each term is bounded by
\(n^{k-1}R^h\prod_{b=1}^k a_{i_b}\). Induction from equality for
\(k=1\) gives the coefficient \(\binom{k-1}{2}+k-1=\binom{k}{2}\)
at step \(k\ge2\). Average over the permutations.
\end{proof}

\subsection{The angular comparison}

We can now compare the two sides of \eqref{eq:exact} on the same
compact set of expectations. The phase \(e^{\ii\theta}\) acts on a
term of tensor degree \(D\) by \(e^{\ii D\theta}\), whereas the
second moment operator introduces one sine for each Lie factor.

\begin{proposition}[Angular comparison]\label{prop:master}
Under the hypotheses of Theorem~\ref{thm:main}, take the
decomposition \eqref{eq:leading} with \(m,p,q,D\) as in
Section~\ref{subsec:two-degrees}. For any skew-Hermitian evaluation
\(F\) and any \(\theta\in\R\), put
\[
 \alpha_\theta=\ii^m e^{\ii D\theta},\qquad
 q_\theta(x)=q\bigl((-2\sin(h_j\theta)x_j)_j\bigr).
\]
Then
\begin{equation}\label{eq:master}
       2\max_{x\in K}\Re\bigl(\alpha_\theta q(x)\bigr)
                  \le\max_{y\in K}q_\theta(y).
\end{equation}
\end{proposition}

\begin{proof}
Fix \(F\) and \(\theta\). We choose \(n\) to grow fast enough that
lower PBW degrees are negligible, even when their tensor degree
exceeds \(D\). Express \(P\) as a linear combination of products
of at most \(m-1\) homogeneous Lie factors. Choose a positive
integer \(\ell\) bounding the total tensor degrees of these products.
By \eqref{eq:lie-scaling} and \eqref{eq:dual-norm},
\[
             \|N(P)\|+\|\Gamma_N(P)\|=O(n^{m-1}R^\ell).
\]
Let \(R\) tend to infinity through the positive integers and put
\(n=R^{\ell+1}\), \(b=n^mR^D\).
Dividing by \(b\) makes the preceding error
\(O(n^{-1}R^{\ell-D})=O(R^{-D-1})\).
For a monomial of \(p\) of weight \(h<D\), the analogous bound after
division is \(O(R^{h-D})=O(R^{-1})\). For the terms of weight \(D\),
\eqref{eq:phases} gives the exact evaluation of \(\sym_H q\), and
Lemma~\ref{lem:commutator} gives a normalised error \(O(n^{-1})\)
for its trace dual. We obtain
\begin{align}
 b^{-1}N(A)   &=\alpha_\theta Q_n^Y(q)+E_n, \label{eq:normal-left}\\
 b^{-1}\Gamma_N(A) &=Q_n^Y(q_\theta)+G_n, \label{eq:normal-right}\\
 \|E_n\|+\|G_n\|&=O(R^{-1}).\notag
\end{align}

Both terms defining the difference \(E_n\) are polynomials in
collective matrices. Thus \(E_n\) commutes with the same \(W_n\) as
\(Q_n^Y(q)\). Proposition~\ref{prop:limit} applied along the chosen
tensor sizes gives
\[
       b^{-1}s(N(A))\longrightarrow
                        \max_{x\in K}\Re(\alpha_\theta q(x)).
\]
On the right, \(G_n\) is Hermitian, so Lemma~\ref{lem:upper} gives
\[
       \limsup_{R\to\infty} b^{-1}\lambda_{\max}(\Gamma_N(A))
                              \le\max_{y\in K}q_\theta(y).
\]
Apply \eqref{eq:exact} at each finite evaluation, divide by \(b>0\),
and pass to the limit.
\end{proof}

\section{Excluding higher PBW degrees}\label{sec:exclude}

We continue with the supposition \(m>2\). Choose \(\eta>1\) so
close to one that \(\eta^m<2\), and use Lemma~\ref{lem:contract}
to fix \(F\) for the independent family \(H\) in \eqref{eq:leading}.
Then \(K\) is a compact neighbourhood of zero, and
\eqref{eq:degree-contraction} holds. In particular, every \(x\in\R^r\)
has a positive multiple in \(K\). Homogeneity therefore extends any
sign condition on \(q\) from \(K\) to \(\R^r\).

\paragraph{Odd \(m\).}
Write \(\ii^m=\ii\varepsilon\) with \(\varepsilon=\pm1\).
Since \(K\) is bounded and \(q\) is homogeneous of degree \(m\),
\(\max_K|q_\theta|=O(|\theta|^m)\) as \(\theta\to0\).
For each fixed \(x\in K\), \eqref{eq:master} yields
\[
             -2\varepsilon\sin(D\theta)q(x)\le C\theta^2
                         \qquad(|\theta|\le1).
\]
Subtract the right side. The resulting function has a local maximum
at zero, so its derivative \(-2\varepsilon Dq(x)\) vanishes there.
Thus \(q=0\) on \(K\), contradicting \(q\ne0\).

\paragraph{Degrees divisible by four.}
Here \(\ii^m=1\). At \(\theta=0\) the right side of
\eqref{eq:master} is zero, so \(q\le0\) everywhere. At
\(\theta=\pi/D\) we have \(\alpha_\theta=-1\) and \(q_\theta\le0\),
so \(2\max_K(-q)\le0\), again impossible.

\paragraph{Degrees congruent to two modulo four.}
Now \(\ii^m=-1\) and \(m\ge6\). Taking \(\theta=0\) gives
\(q\ge0\) everywhere. Thus \(M=\max_K q>0\). At \(\theta=\pi/D\),
\eqref{eq:master} becomes
\begin{equation}\label{eq:last-angle}
             2M\le \max_{y\in K} q\bigl((-b_{h_j} y_j)_j\bigr),
             \qquad b_h=2\sin(\pi h/D).
\end{equation}
Some \(b_h\) may exceed one. The two degrees in
\eqref{eq:two-degrees} allow a common rescaling of the multipliers.

For each monomial \(x_{i_1}\cdots x_{i_m}\) of \(q\), the angles
\(\pi h_{i_a}/D\) sum to \(\pi\). Their mean is therefore
\(\gamma=\pi/m\). Taking the tangent to the sine at this point
gives an exponential upper bound whose product is the same for
every monomial.

Put \(c=\cot\gamma\). Concavity of sine on
\([0,\pi]\) and \(1+t\le e^t\) give
\[
 \sin x\le\sin\gamma+\cos\gamma(x-\gamma)
         \le\sin\gamma\,e^{c(x-\gamma)}\qquad (0\le x\le\pi).
\]
Consequently, with \(u=2\sin\gamma\,e^{-c\gamma}\) and
\(v=e^{c\pi/D}\),
\[
  0\le b_h\le uv^h\quad(0\le h\le D),\qquad
  u^m v^D=(2\sin(\pi/m))^m\le1 .
\]
Define \(c_h=b_h/(uv^h)\) for \(h\le D\) and \(c_h=0\) otherwise.
For each \(y\in K\), \eqref{eq:degree-contraction} gives \(z\in K\)
such that \(c_{h_j}y_j=\eta z_j\) for every \(j\). Since every
variable occurring in \(q\) has weight at most \(D\),
\eqref{eq:two-degrees} and evenness of \(m\) yield
\[
 q\bigl((-b_{h_j}y_j)_j\bigr)
     =q\bigl((-u v^{h_j}\eta z_j)_j\bigr)
     =u^m v^D\eta^m q(z)\le\eta^m M<2M.
\]
Even for \(m=6\), when \(u^m v^D=1\), the choice \(\eta^m<2\)
makes the last inequality strict. This contradicts
\eqref{eq:last-angle}. All cases have led to a
contradiction, proving \(A\in\F_2\).

\section{Positivity of the quadratic term}\label{sec:quadratic}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Symmetrising products of length two as in Section~\ref{sec:symbol}
gives
\[
              A=H_0+\sym_H q
\]
for a Lie polynomial \(H_0\), a finite linearly independent family
\(H=(H_1,\ldots,H_r)\) in \(L\), and a homogeneous quadratic
polynomial \(q\) on \(\R^r\). Indeed, we can take a basis of the span
of the Lie factors in the quadratic terms. The difference between
each product and its symmetrisation is half a bracket. All Lie
polynomials have zero scalar term, so \(A_0=0\) eliminates the
remaining constant. If the quadratic part is zero, the empty sum
suffices.

Take \(F\) from Lemma~\ref{lem:separate} and \(Y_j=-\ii F(H_j)\).
Here we need only that \(K_Y\) contains a neighbourhood of zero.
Use \(N_n(v)=J_n(F(v))\), with no dilation or phase. Since \(J_n\)
preserves brackets, \(N_n(U)=J_n(F(U))\) for every \(U\in L\),
including inhomogeneous ones. We have the exact identity
\[
       n^{-2}N_n(A)=-Q_n^Y(q)+n^{-1}T_n(F(H_0)).
\]
The minus sign comes from \(F(H_j)=\ii Y_j\). The last term
commutes with \(W_n\) by Lemma~\ref{lem:moments} and has norm at most
\(\|F(H_0)\|/n\). Corollary~\ref{cor:skew-sign} and
Proposition~\ref{prop:limit} now give
\[
       \max_{x\in K_Y}(-q(x))
                  =\lim_{n\to\infty} n^{-2}s(N_n(A))\le0 .
\]
By homogeneity, \(q\) is nonnegative on all of \(\R^r\).

Write \(q(x)=x^{\mathsf T}Qx\) with \(Q\) real symmetric.
Positive semidefiniteness gives \(2Q=B^{\mathsf T}B\) for a real
matrix \(B\). Each \(\widetilde H_j=\sum_i B_{ji}H_i\) is a Lie
polynomial.
Since the coefficients of \(Q\) are symmetric,
\[
 \sym_H q
 =\sum_{i,k}Q_{ik}\frac{H_iH_k+H_kH_i}{2}
 =\frac12\sum_j\Bigl(\sum_i B_{ji}H_i\Bigr)^2
 =\frac12\sum_j\widetilde H_j^2 .
\]
This proves \eqref{eq:squares}.
\end{proof}

\section{The law of the random series}\label{sec:law}

The first level of \(X\) already recovers the classical Gaussian
conclusion. Indeed, put \(v_j=\pi_1 H_j\) in \eqref{eq:squares}.
For \(\xi\in V^*\), the scalar development associated with
\(\ii\xi\) annihilates all Lie brackets. By \eqref{eq:means},
\[
 \E\exp\!\big(\ii\xi(\pi_1 X)\big)
    =\exp\!\left(\ii\xi(v_0)-\tfrac12\sum_{j=1}^r\xi(v_j)^2\right).
\]
Thus \(\pi_1X\) is Gaussian, possibly degenerate, with mean \(v_0\)
and covariance \(\sum_{j=1}^r v_j\otimes v_j\). In one dimension
this determines the law of \(X\). In higher dimensions, the bracket
example in Section~\ref{sec:main} shows that \(\pi_1X\) may vanish almost surely
even when \(\pi_2X\) is random. To describe the law of the whole
series we retain the Lie polynomials \(H_j\).

For a signature cumulant in \(L+LL\) with positive semidefinite
quadratic part,~\cite[Theorem~2.21]{CFRL}
identifies the law of \(X\) as the time-one law of a diffusion.
Theorem~\ref{thm:main} shows that polynomiality alone forces both
conditions. We give a direct proof of the resulting description
of the law in tensor coordinates.

\begin{corollary}[Stochastic realisation]\label{cor:law}
Let \(A\) have the form \eqref{eq:squares} and let \(W^1,\ldots,W^r\)
be independent standard Brownian motions. Interpret the Stratonovich
equation
\begin{equation}\label{eq:SDE}
  dG_t=G_tH_0\,dt+\sum_{j=1}^r G_tH_j\circ dW^j_t,\qquad G_0=1 ,
\end{equation}
in each finite tensor truncation. Then \(G_t\) is grouplike almost
surely, with integrable word coefficients and
\(\E G_t=\exp_\otimes(tA)\) for \(t\ge0\).
Every \(X\) as in Theorem~\ref{thm:main} with signature cumulant \(A\)
has the law of \(G_1\).
\end{corollary}

\begin{proof}
At level \(N\ge0\) we work in
\(T^{(N)}(V)=\bigoplus_{j=0}^N V^{\otimes j}\), discarding terms of
degree above \(N\) in every product. Equation~\eqref{eq:SDE} is then
a finite-dimensional linear equation. It has a unique strong solution
with moments of all orders on compact time intervals. We drive all
truncations by the same Brownian motions. Projection onto a lower
truncation preserves products, so pathwise uniqueness gives consistency.
The solutions thus define a random series \(G_t\) with scalar term one.

Equivalently, take the Stratonovich signature of the time-augmented
Brownian motion \((s,W_s^1,\ldots,W_s^r)_{0\le s\le t}\) and substitute
\(H_0,H_1,\ldots,H_r\) for its time and spatial letters, respectively.
This substitution is finite at each level since the \(H_j\) have
zero scalar term. The recursion for iterated Stratonovich integrals
then gives \eqref{eq:SDE}.

To check the coproduct identity, truncate the two tensor factors at
\emph{total} degree \(N\), retaining bidegrees \((p,q)\) with
\(p+q\le N\). The coproduct is an algebra homomorphism from
\(T^{(N)}(V)\) to this truncated algebra. Since every \(H_j\) is
primitive, \(\Delta G_t\) solves \eqref{eq:SDE} with coefficients
\(H_j\otimes1+1\otimes H_j\) and initial value \(1\otimes1\).
The Stratonovich product rule gives the same equation for
\(G_t\otimes G_t\). Uniqueness for every \(N\) proves grouplikeness.

The It\^o drift of \eqref{eq:SDE} is
\(G_t(H_0+\frac12\sum_{j=1}^r H_j^2)=G_tA\).
In each truncation the stochastic integrals in It\^o form have mean
zero by the second moment bound. Hence
\(\frac{d}{dt}\E G_t=(\E G_t)A\), giving the asserted expectation.

It remains to pass from equality of expected signatures to equality
in law. We use the uniqueness theorem of~\cite[Proposition~6.1]{IlyaLyons}. It applies
to random grouplike series of infinite radius of convergence whose
common expected signature also has infinite radius of convergence.
Equip \(V\) with the \(\ell^1\)-norm in the chosen basis. Its
projective tensor norm on level \(j\) is the coefficient norm
\(\ell_j\). Indeed, expanding in words gives one inequality, and
\(\ell_j\) is multiplicative on elementary tensors, giving the other
by the triangle inequality. Thus the space of series of infinite
radius of convergence in \cite[Proposition~2.3 and Corollary~2.5]{IlyaLyons}
is
\[
 E(V)=\{x\in T((V)):\|x\|_s<\infty\text{ for every }s>0\}.
\]
By \eqref{eq:majorant}, the common expectation \(\exp_\otimes A\)
belongs to \(E(V)\). For \(X\) and \(G_1\) the proof of
Lemma~\ref{lem:integrability} gives the same conclusion almost surely,
by intersecting the full-measure events for positive integers \(s\)
and using monotonicity. The norms for these integers generate the
topology of \(E(V)\). The truncations are measurable and converge
almost surely in all these norms, so \(X\) and \(G_1\) have measurable
\(E(V)\)-valued versions. The uniqueness theorem now gives
\(X\overset{\mathrm{law}}=G_1\).
\end{proof}

\printbibliography
\end{document}